\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdfauthor={Robert Barritz},pdftitle={The sharp height-four cutoff for P-partition uniqueness}]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]

\newcommand{\sh}{\operatorname{sh}}
\PaperTitle{The sharp height-four cutoff for $P$-partition uniqueness}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{9 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For naturally labeled posets of Greene shape $(4,2,2,1^k)$, the $P$-partition
generating function distinguishes all orders up to isomorphism exactly when
$k\leq 4$. At $k=4$, the uppermost maximum antichain leaves a five-element
marked core. Given height four, two chains can exceed the target bound
only by using all five core elements and two distinct attachments.
Exhaustive enumeration
and three exact specializations separate 4,837,304 isomorphism classes.
Common isolate padding transfers the exclusion to smaller $k$. A checked
instance of the previously published collision family gives equality at $k=5$.
\end{abstract}
\PaperAssuranceStatus{The cutoff theorem is provisional. Two implementations
agree on the complete twelve-element list, and a separate calculation
checks every recorded evaluation. The enumeration and its replay share
the reduction to a marked core. The completeness and isolate-padding
arguments are written proofs whose correspondence to the checked
computation still needs stronger verification before the cutoff can be
treated as established. No qualified human mathematical examination is
documented.}

\section{Introduction}
For a naturally labeled finite poset $P$, write
\[
K_P(\mathbf{x})=\sum_{f:P\to\mathbb Z_{>0}}\prod_{v\in P}x_{f(v)},
\]
where the sum is over weakly order-preserving maps. Natural labels increase
along strict comparisons, so this series depends only on the underlying
order. Let $c_r(P)$ be the largest size of a union of $r$ chains, with
$c_0(P)=0$. The nonzero differences $c_r(P)-c_{r-1}(P)$ form the Greene shape
$\sh(P)$. The first part is the height, and the number of parts is the
width \cite{Greene,LW}.

Liu and Weselcouch show that $K_P$ determines $\sh(P)$
\cite[Corollary~3.12]{LW}. Their collision constructions require a shape
containing $(3,3,1)$ or $(2,2,2,2)$, and they leave the family
$(h,2,2,1^k)$ open \cite[Section~5]{LW}. The companion construction gives
connected collisions for $h\geq3$ and $k\geq5$ \cite[Theorem~1]{Seed}.
The earlier height-three paper \cite[Theorem~1.1]{HeightThree} gives the
same cutoff there by a separate finite computation. We determine the
cutoff at height four.

\begin{theorem}\label{thm:cutoff}
For every integer $k\geq0$, among naturally labeled finite posets of Greene
shape $(4,2,2,1^k)$ there is a pair of nonisomorphic posets with equal
$P$-partition generating functions if and only if $k\geq5$.
\end{theorem}

It suffices to exclude collisions on twelve elements and to check one
thirteen-element pair. Section~\ref{sec:core} describes exactly which
orders enter the twelve-element calculation. Section~\ref{sec:eval} gives
the separation, and Section~\ref{sec:transfer} transfers both bounds.

\section{The five-element core}\label{sec:core}
We adapt the marked-core representation of \cite{HeightThree}. At $k=4$ the
order has size twelve and width seven. By \cite[Lemma~4.10]{LW}, it has a
unique maximum antichain $A$ whose generated ideal contains every maximum
antichain. Call this the \emph{uppermost} maximum antichain.

\subsection{Marked core and legal attachments}
Every vertex outside $A$ is comparable to a vertex of $A$ by maximality.
No vertex can be both below and above $A$, since that would give two
comparable vertices of $A$. Thus the five-element core $C=P\setminus A$
has a distinguished ideal $L$ of vertices below $A$ and complementary
filter $U$ of vertices above $A$. The fact that $L$ is an ideal follows
from transitivity.

An attachment $a\in A$ specifies a set $D_a\subseteq L$ below it and a
set $E_a\subseteq U$ above it. Equivalently it specifies the mask
$T_a=D_a\cup E_a$. The legal choices satisfy
\[
\begin{gathered}
 D_a\subseteq L\text{ is an ideal of }C,\qquad
 E_a\subseteq U\text{ is a filter of }C,\\
 d<e\text{ for every }d\in D_a,\ e\in E_a.
\end{gathered}
\]
These conditions are necessary by transitivity. Conversely, retain the
relations of $C$ and put $D_a<a<E_a$ for each attachment, with no
relations between attachments. A transitivity check involving one
attachment uses the three displayed conditions. A comparison between two
attachments through a core vertex would require a core vertex in both
$U$ and $L$. Hence legal attachments coexist and the specified relation
is already a strict partial order.

For an antichain $B$ in $C$, put $m(B)=|\{a\in A:T_a\cap B=\varnothing\}|$.
The largest antichain meeting the core in $B$ has size $|B|+m(B)$.
The following conditions therefore test width seven and uppermostness
together:
\begin{equation}\label{eq:width}
 |B|+m(B)\leq7
 \quad\text{for all antichains }B\subseteq C,\qquad
 |B|+m(B)<7\quad\text{if }B\cap U\ne\varnothing.
\end{equation}
Here $m(\varnothing)=7$. The weak inequality gives width seven, so
each core vertex is comparable to an attachment. The ideal generated
by $A$ is therefore $A\cup L$. The strict inequality says exactly that
no maximum antichain meets its complement $U$.

Any order isomorphism sends $A$ to $A$ and induces an isomorphism of the
marked cores. Conversely, a marked-core isomorphism carrying one multiset
of attachment masks to another extends to an order isomorphism by matching
the attachments of each mask. We take one representative of each marked
core and the least sorted mask tuple in each orbit under its
marking-preserving automorphisms. This quotient compares orders up to
isomorphism and permits isolates, represented by the empty mask.

\subsection{Testing the Greene shape}
At order twelve and width seven, the target is equivalent to height four
and $c_2(P)\leq6$. The remaining six parts sum to eight, and the bound
on $c_2$ makes each of them at most two. They must then be two twos and
four ones.

A chain uses at most one attachment. It consists of a core chain,
possibly with an attachment inserted at the cut between its lower and
upper vertices. The mask contains the entire core part of any chain
using that attachment. Conversely, a core chain contained in a mask
extends by that attachment, since $L$ is an ideal and $U$ a filter.
This tests both the existence of a four-chain and the absence of any
longer chain by inspecting the core and its individual masks.

To test $c_2$, we may use disjoint chains by deleting overlaps from one
of the two chains. Under the height-four bound, a union of at least
seven points must use all five core points and two distinct attachments.
The two core parts have sizes two and three. It follows that the only
obstruction is a partition of $C$ into a two-chain and a three-chain
with their supports contained in the masks of two different
attachments. In particular, two copies of the same mask can serve as
different vertices. The primary generator tests these complementary
supports. The separate traversal assembles each order and tests for a
four-chain disjoint from a three-chain directly.

For example, take two disjoint lower-marked core chains $x<y<z$ and $s<t$.
Attach $a$ above the first and $b$ above the second. With five more
isolated attachments this order has width seven and height four, but
the chains $x<y<z<a$ and $s<t<b$ cover seven points.

\section{Exact separation}\label{sec:eval}
The generator enumerates all transitive forward relations on five
points with the initial segment marked lower. This covers every marked
core because a linear extension can place its lower ideal first.
This gives 576 marked classes. A separate inventory check starts with
63 unmarked orders from a second project generator, marks each ideal,
and checks isomorphism, automorphisms and legal masks. A core is
omitted if its height is five, or if its height is below four and no
legal mask contains a three-chain. The 362 viable cores give 36,690,234
multisets after removing masks that create a five-chain. Both
traversals apply \eqref{eq:width} and agree on all 4,837,304 retained rows.

For a palette of positive integers $(x_1,\ldots,x_q)$, set all later
variables to zero. In the primary calculation, fix a weakly
order-preserving coloring $g$ of the core by $1,\ldots,q$. An attachment
$a$ may use any color in the interval
\[
 \max_{d\in D_a}g(d)\ \leq\ g(a)\ \leq\ \min_{e\in E_a}g(e),
\]
with endpoint defaults $1$ and $q$. Its contribution is the sum of the
weights in that interval. Multiplying the contributions over attachments
and multiplying by $\prod_{v\in C}x_{g(v)}$, then summing over $g$,
gives the exact specialization of $K_P$.

The independent evaluator instead uses the chain of ideals of
vertices with colors at most $i$. If the prefix grows from $I$ to $J$
at color $i$, the added weight is $x_i^{|J\setminus I|}$. A weighted
subset transform sums over $I\subseteq J$, discarding nonideal
prefixes. Every weak coloring gives one such sequence and conversely.
The sum of the largest palette is 39, so each intermediate
nonnegative count is bounded by $39^{12}<2^{64}$ and fits in an
unsigned 64-bit integer.

\begin{table}[htbp]
\centering
\begin{tabular}{lrrr}
\toprule
Palette & Evaluated orders & Tied pairs & Cross-core tied pairs\\
\midrule
$(1,2,4)$ & $4{,}837{,}304$ & $192{,}996$ & $55{,}893$\\
$(2,3,5,7)$ & $354{,}562$ & $81$ & $0$\\
$(3,5,7,11,13)$ & $162$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\caption{Exact global refinement. Ties are cumulative through the
current palette. Each later row evaluates the orders still tied.}
\label{tab:values}
\end{table}

Equal first values enter the same disk partition, even across cores.
Later palettes refine the classes by exact integer equality. The separate
checks reconstruct routing and refinement membership and verify every
recorded value. Table~\ref{tab:values} leaves no tied pair, so equality
of the full series is impossible at $k=4$.

\section{Transferring the bound}\label{sec:transfer}
Isolate padding appears in the proof of \cite[Theorem~5.5]{LW}.
Adding an isolated point appends a part of size one to the Greene shape.
Indeed the new maximum union of $r$ chains has size
$\max(c_r(P),1+c_{r-1}(P))$. This leaves the original positive parts
unchanged and adds one after them. Disjoint union with an isolate
multiplies the series by $\sum_i x_i$. An isomorphism between two orders
with the same number of added isolates would identify their induced
orders after removing all isolates and would force equal original isolate
counts. Thus adding common isolates preserves nonisomorphism. A collision
at $k<4$ would yield one at $k=4$.

For the other direction, take the published twelve-element pair from
\cite[Table~1 and Section~3]{Seed}. Its common core is
$\ell<u_1,u_2,u_3$, with the three upper vertices incomparable.
Table~\ref{tab:seed} gives the numbers of attachments. A marked
attachment lies above $\ell$, an unmarked one is incomparable to
$\ell$, and each lies below exactly the indicated upper vertices.
The eight attachments are mutually incomparable. These data determine
the pair completely. Add one new least element to each order.

\begin{table}[htbp]
\centering
\begin{tabular}{lcc}
\toprule
Upper neighbors & First order & Second order\\
\midrule
$\{u_1\}$ & $(0,1)$ & $(0,0)$\\
$\{u_2\}$ & $(0,0)$ & $(1,0)$\\
$\{u_3\}$ & $(1,0)$ & $(0,1)$\\
$\{u_2,u_3\}$ & $(0,2)$ & $(0,1)$\\
$\{u_1,u_3\}$ & $(1,0)$ & $(2,0)$\\
$\{u_1,u_2\}$ & $(2,1)$ & $(1,2)$\\
\bottomrule
\end{tabular}
\caption{The published seed before the new minimum is added. Entries are
counts of marked and unmarked attachments.}
\label{tab:seed}
\end{table}

The new minimum is the ordinal sum $\mathbf{1}\oplus P$, covered by the
shape rule in the proof of \cite[Theorem~5.5]{LW}. Indeed, $c_r$ increases
by one for every $r\geq1$, so only the first part increases. Deleting the unique minimum recovers the old
orders, so nonisomorphism is preserved. In the monomial basis the new
point either uses a color strictly before the least old color or uses
that same color. Thus $M_{(a_1,\ldots,a_j)}$ is sent linearly to
$M_{(1,a_1,\ldots,a_j)}+M_{(a_1+1,a_2,\ldots,a_j)}$. The construction
therefore preserves equality. The executable positive check separately
recomputes shape, nonisomorphism, and all 4,096 coefficients in each of
the monomial and fundamental bases for the two thirteen-element orders.
Common isolates give the required pairs for every $k>5$.

\clearpage
\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
For $2\leq h\leq4$ and $0\leq k\leq4$, the series distinguishes
naturally labeled orders of shape $(h,2,2,1^k)$. Indeed, adjoining
$4-h$ successive common minima would lift any collision to height
four. The exclusion includes disconnected orders. At height three,
the published seed and isolate padding give the converse, recovering
the cutoff of \cite[Theorem~1.1]{HeightThree}. Height-two uniqueness
for this shape at every $k$ already follows from
\cite[Corollary~1.2]{HeightTwo}. The exclusion for heights above four
requires separate arguments.
\subsection{Research standard, status and verification}
The author follows his published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version 2.6, editorial edition 2 \cite{AIMR}.
Theorem~\ref{thm:cutoff} is a candidate theorem. Its evidence combines the
written reduction and padding arguments, exhaustive exact computation,
a separate coverage traversal and value checker, and an exact witness.
The two local traversals use the same width and uppermostness criterion
\eqref{eq:width} and share the core inventory, orbit convention and
several helpers. The report describes the separate direct check.
\subsection{AI assistance and actual human assessment}
OpenAI Codex developed the enumeration and verifiers, examined the
mathematical arguments, and prepared the manuscript. A fresh AI context
was given only the statement and definitions for an adversarial attack.
Claude (Anthropic) adversarially reviewed Revision~1 and reported an
independent direct check of the assembled orders and exact regeneration
of the finite results. Robert Barritz directed the project and retains responsibility for
release and corrections. No qualified human mathematical examination
is documented.
\subsection{Tools and computational resources}
The reference computation used CPython 3.14.6, NetworkX 3.6.1, and C\#
compiled with the x64 Windows .NET Framework compiler. The computations
use exact integers. The report records the guarded reference run and
the independence and resource limits.
\subsection{Reproducibility and supporting material}
The paper and its support ZIP share the version record
\href{https://doi.org/10.5281/zenodo.24092446}{doi:10.5281/zenodo.24092446}.
Start with \texttt{README.md} in
\nolinkurl{Height_four_P_partition_cutoff_V1_support.zip}.
It links to the claim map, assurance record and the
\emph{Verification and Reproducibility Report} at
\par\nobreak\noindent
\nolinkurl{report/Verification_and_reproducibility_report_V1.pdf}.
The support contains the exact inputs, source and reader replay instructions.
\subsection{Reuse and declarations}
Original material is offered under CC0 1.0 Universal. Cited works retain
their applicable rights.
\subsection{Corrections}
Report possible corrections at \url{https://tally.so/r/XxVr7O}, identifying
the edition and affected statement. Released editions will be preserved
and substantive corrections linked to the affected version under \cite{AIMR}.

\begingroup\raggedright

\endgroup
\end{document}